\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Lafforgue Assembly for All Unconditional Completions of Locally Compact Groups and Étale Groupoids},pdfauthor={Sayed Barez}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\allowdisplaybreaks[1]
\title{\LARGE Lafforgue Assembly for All Unconditional\\[3pt]Completions of Locally Compact
Groups\\[3pt]and \'Etale Groupoids}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that the Lafforgue assembly map is an isomorphism for every unconditional Banach algebra completion of a second countable locally compact Hausdorff group or a second countable locally compact Hausdorff \'etale groupoid, with separable complex $C^*$-algebra coefficients. The proof estimates matrix row sums at each arrow before applying the unconditional norm. A deformation on spaces of step functions gives almost idempotents with small propagation, and Bott multiplication reduces their classes to proper subgroupoids or almost connected stabilizers. For countable discrete groups whose finitely generated subgroups have zero lower decay rate, we deduce the reduced Baum--Connes conjecture with trivial coefficients.
\end{abstract}

\section{Introduction}

For an unconditional norm on a convolution algebra, pointwise domination of absolute values implies
domination of norms. This order property makes it possible to compare the crossed products associated to
quite different analytic completions. We prove Lafforgue's assembly conjecture in two settings.
Throughout, coefficients are separable complex $G$-$C^*$-algebras, all groupoids and groups are second
countable, locally compact and Hausdorff, and the grading is modulo two.

Let $D$ be a Banach algebra completion of $C_c(G)$ for a submultiplicative norm such that
\[
  |f(g)|\le |h(g)|\quad(g\in G)\quad\Longrightarrow\quad
       \|f\|_D\le\|h\|_D .
\]
We use counting measures for an \'etale groupoid and left Haar measure for a group. For coefficients
$A$, the norm defining $D(G,A)$ is the $D$-norm of the function of fibre norms, interpreted by upper
envelopes as in \cite[Definitions 5.1--5.2]{P}. Write
\[
 \mu_{D,A}\colon K_*^{\mathrm{top}}(G,A)\longrightarrow K_*(D(G,A))
\]
for the assembly map of \cite{L,LG,P}.

\begin{theorem}[Groupoids]\label{th:et}
For every \'etale groupoid $G$, every unconditional completion $D$ and every coefficient algebra $A$,
the map $\mu_{D,A}$ is an isomorphism in both degrees.
\end{theorem}

\begin{theorem}[Groups]\label{th:gp}
For every locally compact group $G$, every unconditional completion $D$ and every coefficient algebra
$A$, the map $\mu_{D,A}$ is an isomorphism in both degrees.
\end{theorem}

For $X=G^{(0)}$ and $G$ \'etale, Theorem~\ref{th:et} includes the Bost conjecture for the norm
$\sup_{x\in X}\sum_{r(g)=x}|f(g)|$ and for the maximum of this norm and its source analogue.
Theorem~\ref{th:gp} includes $L^1(G)$ for nondiscrete groups. A separate spectral radius comparison
gives a consequence for the reduced group algebra.

\begin{theorem}[Reduced assembly]\label{th:rd}
Let $\Gamma$ be a countable discrete group. Suppose that for each finitely generated subgroup $H$, with
its own word metric, there are radii $R\to\infty$ along which
\[
  \sup_{\substack{0\ne f\in\mathbb C[H]\\ \operatorname{supp} f\subseteq B_R}}
     \frac{\|\lambda_H(f)\|}{\|f\|_2}=\exp(o(R)).
\]
Then the reduced Baum--Connes assembly map for $\Gamma$ with trivial coefficients is an isomorphism. In
particular this holds for groups with property RD.
\end{theorem}

\subsection*{The comparison of norms}
The decisive estimate concerns a matrix of sections indexed by a finite set that grows during the proof.
We take the largest absolute row sum \emph{at each arrow} and apply the unconditional norm to that one
scalar function. Moving the maximum outside the pointwise estimate would lose the control needed for the
deformation. We construct a scalar convolution majorant that is uniform in the initial row, even when
the row depends on the arrow.

Gu's proof for $L^1$ of locally compact groups \cite{Q} supplies the path deformation, the formal
curvature calculation and the Bott argument. The memory interval, concentration scores and finite sample
strings come from \cite[Sections 3--6]{O}. We develop the estimates for arbitrary $D$ directly. Over an
\'etale groupoid the discrete fibres vary with the unit, so we use continuous statistics and sample
along local bisections. The resulting Bott construction involves proper subgroupoids of matrix
amplifications. The categorical reduction uses B\"onicke and Proietti \cite{BP} and Paravicini \cite{P}.

Lemma~\ref{lem:stat} supplies the variance estimate used in Section~\ref{sec:5}.
Sections~\ref{sec:1}--\ref{sec:7} prove Theorem~\ref{th:et}. Section~\ref{sec:8} proves
Theorem~\ref{th:rd} by the decay rate comparison of \cite{MTY}. Section~\ref{sec:9} proves
Theorem~\ref{th:gp} using a discrete coset space and estimates on completed outputs.

\section{Reduction to a vanishing theorem}\label{sec:1}

Write \(F_i(A)=K_i(D(G,A))\). We spell out the standard functorial reduction. On any fixed compact set
\(K\subset G\) the scalar norm is equivalent to the supremum norm for functions supported there. For the
upper bound majorize by a compactly supported continuous cutoff. A function supported on units has norm
at least its supremum. On an open set where it exceeds \(a>0\) in absolute value take a nonzero bump
\(b\) supported there. Then \(a\|b\|\le\|fb\|\le\|f\|\|b\|\). For general functions multiply their
absolute values by convolution on the right with bumps supported in inverse bisections equal to one on a
finite chart cover of \(K\), and restrict to units. This bounds the supremum on \(K\) by a fixed
multiple of the norm even for functions supported elsewhere. The estimates apply to coefficient sections
by majorization. The completion thus consists faithfully of sections. Indeed compactly supported scalar
cutoffs between zero and one acting by pointwise multiplication are contractions and an exhaustion
converges strongly to the identity. Absolute values, pointwise domination and compact cutoffs can
throughout be applied first on compact supports and then by continuity. For an upper semicontinuous
nonnegative function of compact support take the infimum over continuous compactly supported majorants.
Products under convolution satisfy the corresponding estimates by taking majorants first.

\subsection{Descent to equivariant Kasparov theory}

The functors \(F_i\) are homotopy invariant, split exact and equivariantly stable. Here are details of
the stability and descent used in this assertion. An invariant full corner \(pBp\) in a \(G\)-algebra
gives the corner \(pD(G,B)p\) by the multiplier actions. It is full since finite sums from \(BpB\)
approximate all coefficients, and multiplication on either side by coefficient sections on units is
convolution. In detail, on a bisection the action identifies the right copy of the coefficient field
with the left one. Locally approximate a section by sums \(b p c\) there, transport the right factor
back, then use a partition of unity and compact cutoffs on units. The compact-support estimates give
density in the completion. The corner and ambient algebras have bounded approximate units on compactly
supported sections locally over units. If their norms over all of \(X\) are unbounded, fullness still
gives a Morita equivalence of nondegenerate Banach algebras by the off-diagonal modules and
multiplication, exactly the full corner argument of \cite[Proposition 5.5 and Corollary 5.7]{P}. In
particular the inclusion induces a \(K\)-isomorphism. This applies to both embeddings of equivariantly
Morita equivalent algebras into their linking algebra. Homotopies act pointwise into continuous paths,
and an equivariant bounded linear section of an extension acts pointwise with the same bound. Thus
equivariantly semisplit extensions give exact Banach algebra extensions. Finite subsums in countable
direct sums give dense union by compact approximation. By the universal property in \cite[Section 1.1,
pp. 7--10]{BP} these are additive functors on \(KK^G\). They are homological by the mapping-cone
description of triangles, using the semisplit cone extensions and their \(K\)-theory exact sequences.
The suspension comparison \(K_i(D(G,SA))\to K_{i+1}(D(G,A))\) is an isomorphism by the two cone
sequences and contractibility of the cones. Equivalently, for the middle term of any mapping-cone
triangle the canonical homomorphism into the mapping cone after completion induces an isomorphism by the
same diagram of extensions.

Any transformation between such functors natural on equivariant homomorphisms is natural on \(KK^G\), by
applying the universal property to the functor into the additive category of arrows. In particular this
applies to the Bost transformation from topological \(K\)-theory (natural by \cite[Theorem 5.11 and
Section 6]{P}). At each cocompact proper space \(Y\) it must therefore equal application of \(F_0\) to
the \(KK\) morphism and evaluation on the cutoff class in \(F_0(C_0(Y))\). Indeed use the same argument
with the functor \(KK^G(C_0(Y),-)\) before taking the limit and evaluate at its identity. This also
proves compatibility with the reduced assembly whenever the completion maps naturally to the reduced
crossed product.

\subsection{Proper coefficients}

For proper \(G\)-algebras over a proper space \(Z\) compare the norms \(D\), \(D+\|\cdot\|_I\) and
reduced via the middle completion, where \(I\) is the maximum of the two fibre sums. The two comparison
maps induce isomorphisms. In fact take the directed subalgebras cut on both ends to compact subsets
\(C\) of \(Z\), meaning sections whose values at \(z\) vanish unless \(z,g^{-1}z\in C\). Their union is
dense by cutoff approximation. The allowed arrows belong to a compact set by properness. On each such
subalgebra all three norms are equivalent, since on a fixed compact set finitely many bisections bound
both sums and regular matrix coefficients bound each coefficient by the reduced norm. The closed
subalgebras are thus identified and continuity of \(K\)-theory gives the claim. The transformations are
consequently isomorphisms on the localizing subcategory generated by proper algebras.

By \cite[Theorem B, Theorem 3.14, Lemma 3.16]{BP} there is a triangle \(P\to A\to N\to \Sigma P\) with
\(P\) in that localizing subcategory and with \(N\) zero in \(KK\) on restriction to each proper open
subgroupoid. The first map induces an isomorphism on the topological side and reduced assembly is an
isomorphism for \(P\). Thus it suffices to prove
\begin{equation}\label{eq:1}
K_0(D(G,N))=0.
\end{equation}
Apply the same assertion to \(SN\) for degree one.

\section{The norm and the moving metric}\label{sec:2}

For the transfer only, compactify \(X\) by a point if needed. Extend \(G\) by its identity there, giving
the unit component its compactified topology and leaving the clopen complement unchanged. This is again
Hausdorff and étale. Continuity of operations at the extra unit follows because a convergent sequence to
it is eventually in the units. Write \(X^+,G^+\) for these spaces, also when no change is needed. Extend
\(N\) by zero. Use the unital Banach algebra
\[
                  B=C(X^+)\ltimes D(G,N)
\]
with scalar functions acting from range and source. The quotient to scalar functions splits. Every class
in \eqref{eq:1} is represented in \(K_0(B)\) by a difference \([p]-[p_0]\) with \(p_0\) the constant
scalar part and \(p\) in the ordinary unitization of the ideal, allowing differences of these. We can
take \(p\) exponentially weighted for some positive exponent.

Here and below use the following norm. Split each coefficient into a scalar on units and an ideal part.
Call these channels \(0,1\). For each channel \(c\) form the scalar function
\[
                 b_c(g)=\max_i\sum_j\|b_{ij,c}(g)\|.
\]
Use \(\|b_0\|_\infty+\|b_1\|_D\) with the majorant convention of Section~\ref{sec:1}. This norm is
equivalent for each fixed size to the ordinary matrix norm. Products are majorized by convolution of the
two pairs of functions, sending a product to channel zero only if both factors are there. This is
submultiplicative, with the identity of norm one. The same calculation works for rectangular matrices
and kernels in which the row sums are replaced by row total variations. One may bound these functions by
scalar convolutions of continuous majorants. Series of such majorants with summable norms converge, give
pointwise majorants by the local lower bound of Section~\ref{sec:1}, and have uniformly small norm tails
outside compact sets. In particular series defined by first using compact truncations with these bounds
are well-defined in the completion.

\subsection{A metric on the fibres}

Choose a continuous length \(\ell\) on \(G^+\), proper, symmetric, subadditive, zero on units and at
least one elsewhere, with uniformly at most \(\exp(CR)\) arrows of length at most \(R\ge1\) in each
range fibre. To do this, sum a countable symmetric family of nonnegative continuous bumps on relatively
compact bisections covering the nonunits, with summable sup norms of total less than \(1/3\). The
resulting positive function \(w\) vanishes at infinity and each fibre sum is at most \(1/3\). Use costs
\(-\log w\) and minimize over all finite nonunit factorizations, permitting the empty word at units.
Sublevel sets are compact by properness of the cost, bounded factor counts and the closed composability
conditions. Any minimizing factorization continues on a bisection neighbourhood, giving upper
semicontinuity, and compact sublevels give lower semicontinuity. The sum of \(e^{-\ell}\) is bounded by
\(\sum_{k\ge0}3^{-k}\) fibrewise. Use the metric \(d(a,b)=\ell(a^{-1}b)\) on \(G^x=r^{-1}(x)\), based at
\(1_x\). All left transports are isometries. Multiplying the majorant in channel one by
\(e^{\kappa\ell}\) gives the weighted norm. For the assertion about \(p\), approximate an idempotent by
a compactly supported perturbation of its scalar part with \(4\|v^2-v\|<1\). This remains strict in a
sufficiently small positive weight. The usual binomial correction
\[
             \mathcal P(v)=\tfrac12+(v-\tfrac12)
                  \sum_{k\ge0}\binom{-1/2}{k}(4(v^2-v))^k
\]
then gives a representative as required.

\subsection{A scalar convolution estimate}

Fix \(\kappa_0>0\) and a bound \(M\) for a pair of nonnegative majorants of \(p\) with this weight,
increasing the bound if necessary. Such majorants in the scalar completions exist by writing \(p\) as an
absolutely convergent series of compactly supported terms and majorizing each. Denote the unweighted
pair by \(a\). For composable increments \(g_0,\ldots,g_m\) put \(b_i=g_0\cdots g_{i-1}\),
\(h=b_{m+1}\), \(\Delta=\sum_i\ell(g_i)\), \(b_0=1_{r(g_0)}\). The coefficient product is
\[
     p(g_0)\alpha_{b_1}(p(g_1))\cdots\alpha_{b_m}(p(g_m)).
\]
Contributions to each channel are taken separately. At each fixed \(h\), absolute row sums of
contributions with a scalar factor bounded by \(C_m e^{\kappa_0\Delta}\), summed over factorizations and
any extra integral variables already included in that bound, are majorized by
\begin{equation}\label{eq:2}
C_m(e^{\kappa_0\ell}a)^{*(m+1)}(h).
\end{equation}
This remains true when the row is selected \emph{after} fixing \(h\), provided the bound was independent
of the initial row. The norm is at most \(C_m M^{m+1}\). This is the replacement for
\cite[(4.6)--(4.7)]{Q}. There is no assumption that \(a\) is summable over a whole fibre.

\section{Continuous concentration statistics}\label{sec:3}

We give the moving-fibre version of \cite[Lemma 5.2]{Q}. On one metric fibre let
\[
\begin{gathered}
 \chi_r(t)=\min(1,(2-t/r)_+),\quad E_y(P)=\sum_z P_z\chi_r(d(y,z)),\\
 \quad q_r(P)=\max_y E_y(P),\quad C_r(P)=(q_r(P)-0.8)_+
\end{gathered}
\]
for probabilities of finite support. A score above \(1/2\) carries more than half the mass in the open
\(2r\)-ball. All such centres lie within \(4r\) of one another.

\begin{lem}\label{lem:stat}
For \(r\ge1,\ r'=6r\) or \(r'=r,\ 0<\epsilon<10^{-3}\), we construct a smooth nonnegative vector
\(Y(P)\) of mass at most two on an auxiliary discrete fibre and a symmetric bilinear form \(B'\) with
entries bounded by one, natural under the transports, satisfying for any average on a finite input
simplex
\begin{equation}\label{eq:3}
\mathbb E B'(Y,Y)-B'(\mathbb E Y,\mathbb E Y)
   \ \ge\ \mathbb E C_r(P)- C_{r'}(\mathbb E P)-30\epsilon.
\end{equation}
The square root of \(\sum_{Y_i>0}|\dot Y_i|^2/Y_i\) in direction \(\delta_a-\delta_b\) is bounded by
\begin{equation}\label{eq:4}
C\epsilon^{-6}d(a,b)
             \begin{cases}1&r'=6r,\\ r&r'=r.\end{cases}
\end{equation}
Derivatives vanish at zero coordinates. All fixed-order derivatives in unit \(\ell^1\)-directions have
\(\ell^1\)-bounds polynomial in \(\epsilon^{-1}\) for fixed \(r\). On local finite input lists the
coordinates and these derivatives are continuous across fibres with locally finite support.
\end{lem}
\begin{proof}

\noindent\emph{The choice of a centre.} Take a smooth squared cutoff \(u\) zero through \(0.65\), one from \(0.75\) on. Use logits with inverse
temperature \(t=C_1r/\epsilon^2\). Normalize weights \(u(E_y)e^{t(E_y-0.8)}\) together with a default
weight 1 to a distribution \(D_y,D_*\). At most \(e^{C' r}\) centres occur. Thus
\[
              \sum_y D_y(E_y-0.8)\ \ge\ C_r(P)-2\epsilon.
\]
Indeed scores worse than the best of the default and active choices by \(\epsilon\) have total
normalized weight at most \(\epsilon\) for sufficiently large \(C_1\). The score derivative is at most
\(d(a,b)/r\). Differentiating the square roots of the unnormalized weights and dividing by the square
root of their sum gives an \(\ell^2\)-bound \(C\epsilon^{-2}d(a,b)\). For cutoff derivatives use
\(e^{-0.05t}\) to absorb the count. Normalizing a vector to unit length costs at most the same bound
once divided by its length. Higher derivatives follow by the product and quotient rules with the same
cutoff observation.

Use two blocks, first \((D_y)_{y\ne *}\), second a distribution \(L\) described below. Pair them
off-diagonally with entries \((H_y(w)-0.8)/2\), symmetrized, with \(H_y(*)=0\). We arrange
\[
 \sum_w L_w H_y(w)\le E_{r',y}(P)+5\epsilon,\qquad
 \sum_w L_w H_y(w)\ge E_y(P)-5\epsilon\quad(D_y>0).
\]
This proves \eqref{eq:3} by averaging the first estimate before multiplying by \(\mathbb E D_y\), and
using the second on each diagonal.

\noindent\emph{Changing the radius.} For both choices of \(r'\), construct a second distribution \(D'_z,D'_*\) by the same rule with
threshold \(0.60\) in place of \(0.80\) and a squared cutoff zero through \(0.52\), one from \(0.57\).
If \(D_y>0\), the default weight \(D'_*\le e^{-0.05t}\), and the conditional mean of the selected
\(E_z\) is at least \(E_y-2\epsilon\) by the same soft maximum bound.

When \(r'=6r\), split each active weight \(D'_z\) between two outcomes at \(z\) with probabilities given
by a smooth squared sine and its squared cosine, so the first probability approximates \(E_z\) to within
\(\epsilon\). For example use exactly \(v(E_z)=E_z\) on \([0.52,1-\epsilon]\), rounding off near 1 by
taking \(1-v=(1-E_z)u_0((1-E_z)/\epsilon)^2\) where \(u_0\) is smooth, zero through \(1/4\) and one from
1. Its square roots on the active range have derivatives \(O(\epsilon^{-1})\). Set \(H_y=0\) on the
second outcome, and on the first use a continuous cutoff of \(d(y,z)\) equal to one through \(4r\) and
zero from \((4+\epsilon)r\). Keep \(D'_*\) as default. Whenever this cutoff is nonzero the \(6r\)-score
at \(y\) is at least \(E_z-\epsilon\). At active \(y\) every active \(z\) is within \(4r\). This gives
both bounds for the first choice of radius. The square root derivative estimate follows from the product
rule and the bound for the normalized weights.

\noindent\emph{The fixed radius.} For the frozen radius \(r'=r\) let \(z\) be an anchor drawn from \(D'\). For a nondefault anchor, the
desired scores are those of the subprobability \(P^z_\xi=P_\xi\chi_{6r}(d(z,\xi))\), with missing mass
at \(*\). They do not exceed the original scores and agree for every active \(y\) since \(d(y,z)<4r\).
Use strings \(w\) of \(b=\lceil C_2r/\epsilon^2\rceil\) symbols. Each symbol has prior weight
\(\chi_{12r}(d(z,\xi))\), with the default of weight one. Use product weights \(u_w\) and let \(H_y(w)\)
be the average of the \(r\)-scores at \(y\) of the symbols, the default contributing zero. Some string
of weight one has all scores within \(\epsilon\) of \(E_y(P^z)\). Indeed independent draws from this
subprobability with default satisfy this by Hoeffding's bound and the uniform \(14r\)-ball count. Other
centres give zero for these draws.

Put \(d_y=H_y(w)-E_y(P^z)\), \(t_1=C_3r/\epsilon^2\) and
\[
 S_w=t_1^{-1}\log\left(1+\sum_y\chi_{26r}(d(z,y))
                            (e^{t_1d_y}+e^{-t_1d_y})\right).
\]
For a positive prior all nonzero discrepancies lie within \(26r\). Thus \(\max|d_y|\le
S_w\le\max|d_y|+\epsilon\). Select the string conditionally with normalized weights \(u_w e^{-t_2S_w}\),
\(t_2=C_4r^2/\epsilon^4\). The total of the prior weights is at most \(\exp(Crb)\), so the conditional
probability of a discrepancy above \(3\epsilon\) is at most \(\epsilon\). Use \(L\) given by the anchor
and its conditional string, with default anchor producing the default outcome. The two estimates follow.
Differentiating \(S_w\) costs at most \(2d(a,b)/r\), by the two Lipschitz cutoffs in the score. The
Fisher norm of the conditional probability derivative is at most twice \(t_2\) times this bound, which
gives \eqref{eq:4} by the product rule for square roots. For fixed \(r\) all higher derivative bounds
follow by differentiating normalized exponentials. Each derivative of a probability is the probability
times the logit derivative minus its average, and inductively one obtains polynomials in the derivative
bounds independent of the number of terms. All constructions use continuous distance cutoffs on bounded
sets. Over locally varying finite input lists and compact subsets of charts these sets have compact
closure by proper length and étaleness. Terms that disappear have zero weight at the boundary. This
proves the required continuity, including that of pairings. No continuous enumeration of a closed metric
ball is assumed.
\end{proof}

\section{Memory kernels}\label{sec:4}

We recall the calculation behind \cite[Sections 4--6]{Q}, spelling out the estimates needed for
\eqref{eq:2}. Fix a unit \(x\). A memory \(z\) is a step function \([-1,0]\to G^x\) with finitely many
jumps, ignoring endpoints, described by a reduced list of labels and increasing jump times. On each open
simplex use differential forms in those times, compatible with deleting zero durations and merging equal
adjacent labels on faces. The coefficient of one basis monomial is a row. Write \(V(z)\) for total jump
distance plus distance of the last label to \(1_x\). The initial and terminal units of a kernel term at
\(h\) are \(r(h),s(h)\). Differential forms in this proof use only derivatives in simplex variables. No
differentiability in the unit space or in the metric is used.

For the increments above, append the labels \(b_i\) for times \(u_i\ge0,\ 1\le i\le m\). Write
\(t_i=\sum_{k\le i}u_k,\ T=t_m\). At time \(s\) let \(F_s z\) be the last unit of memory in relative
coordinates. Read the column at \(h^{-1}F_Tz\). For \(T>1\) this depends only on the appended labels and
times, with variation at most \(\Delta\), and surviving jump differentials are \(dt_i-dT\), including
the join \(t_0=0\) if present.

\subsection{Integration along a path}

Let \(\vartheta\) be a real, transport-invariant smooth one-form in the jump variables depending only on
a closed interior window, and \(\Omega=d\vartheta\). Use the pullbacks
\[
 F^*\Omega=\bar\Omega_s+ds\wedge b_s,\qquad
 y_i=\int_{t_{i-1}}^{t_i} b_s\,ds,\qquad
 \Phi=\exp\int_0^T (F^*\vartheta)(\partial_s)\,ds.
\]
Here \(b_s\) as a differential form is distinct from the prefix arrows \(b_i\). With subscripts for
evaluation at \(t_i\), Stokes gives \(dy_i=\Omega_i-\Omega_{i-1}\),
\(d\log\Phi=\vartheta_m-\vartheta_0-\sum y_i\), \(\Omega_i=\bar\Omega_{t_i}+dt_i\wedge b_{t_i}\).

Define \(T_m(a)\) by pulling the input back from the column, wedging on the left with \(\Phi a\),
integrating the first \(m\) differentials in order \(dt_1\cdots dt_m\) on the ordered cone, and
multiplying by the coefficient product of Section~\ref{sec:2}, summing at fixed \(h\). For \(m=0\) and
\(a=1\) this is an idempotent \(P\). One can calculate first on compatible smooth forms of bounded
degree independent of a neighbourhood of the left endpoint with derivatives bounded by
\(C^{1+\#\mathrm{jumps}}\) at each fixed order. Concatenation gives the product rule
\[
 T_m(a)T_k(c)=(-1)^{k(\deg a-m)}T_{m+k}(a\cdot c).
\]
Indeed the variable shift for the second list is \(t_m\), the second labels are transported by the first
product arrow, and at the join two consecutive increments occur only via their product. They merge by
\(p*p=p\), as happens also on a zero-duration face. The sign moves the \(k\) vertical differentials past
the remaining first degree. This is an equality at each arrow by \eqref{eq:2}. It proves the corner
identities with \(P\), which commutes with \(d+\vartheta\wedge\).

\subsection{The curvature correction}

For clarity the formal curvature correction can be calculated using letters \(h_0,y,o\), giving one
empty interval, one interval decorated by \(y_i\), and the curvature at the current endpoint without a
new interval, respectively. Their parities in the signed product are odd, even, even. Write \(\partial\)
for the commutator with \(D_0=P(d+\vartheta\wedge)\). Before a time cutoff it acts by
\[
 \partial h_0=y-1,\qquad \partial y=[o,h_0],\qquad\partial o=0.
\]
This follows from fibrewise differentiation with the vertical differentials first. For an interval the
orientation gives \(-da+\sum y_i\wedge a\) and the face at zero contributes \(-1\) on \(h_0\). For \(y\)
this gives \(-dy=\Omega_0-\Omega_1\), as the zero-duration face vanishes. A common smooth cutoff of
total time is preserved on faces. In the completed free algebra set
\[
 k=o-1+yk+h_0^2 k^2,\quad w=h_0k,\quad
 \nabla=\partial+[w,-],\quad f=o-1+\partial w+w^2 .
\]
Length recursion determines \(k\), and \(\partial^2=[o-1,-]\) implies \(\nabla f=0\),
\(\nabla^2=[f,-]\). Substitution gives \(f=-h_0\nabla k\), so \((\nabla h_0)\nabla k=h_0[f,k]\). A first
nonzero length of \(\nabla k\) is impossible since \(\nabla h_0\) has constant \(-1\) and the right hand
side starts two lengths later. Thus \(f=0\). The length \(m\) part \(w_m\) has form degree at most
\(m+1\), and its absolute coefficient sum is at most exponential by the majorizing generating series
\(g=2+xg+x^2g^2\).

With a smooth time cutoff \(\chi\) equal to one through 2 and zero from 3, let
\[
 Q=D_0+\sum_{m>0}T_m(\chi(T)w_m),\quad R=P-Q^2,\quad S=QR .
\]
Then \(R\) is even, \(S\) odd,
\begin{equation}\label{eq:5}
RS=SR,\qquad S^2=R^2-R^3.
\end{equation}
In \(Q^2-P\) only \((-1)^m d\chi\wedge w_m\) and the signed concatenations \(w_iw_{m-i}\) with factor
\(\chi(t_i)\chi(T-t_i)-\chi(T)\) remain. These have time support \([2,6]\), hence \(R,S\) are integral
kernels with total times in \([2,9]\), with form degrees before fibre integration bounded by \(m+3\).
The derivative in \(D_0R\) acts only on scalar coefficients in initial variables, since no initial jump
survives in the column.

At \(\vartheta=0\) the remaining terms in \(R\) are independent of the initial memory and have no
initial differentials. Hence \(R=J B_0\) where \(J\) inserts constants in degree zero. On such constants
\(QJ=0\) (positive length terms have no vertical differentials), \(PJ=Jp\), so \(B_0J=p\), \(pB_0=B_0\),
\(S=0\). These equalities include all coefficient channels.

\subsection{Absolute convergence}

For the formal calculation just made, absolute convergence at each fixed parameter follows as in
\cite[Proposition 4.6]{Q}. We give the relevant bounds. A product of \(d\) two-forms of Hilbert--Schmidt
norm at most one, evaluated on \(k=2d\) vectors, is bounded by \(C^k k^{k/4}\) times the product of the
vector norms. On an orthonormal frame the single-form power is bounded by \(d!d^{-d/2}\) from the skew
normal form. Polarize the power at cost \(d^d/d!\), and change frames by the volume bound. With entries
bounded by a constant, each two-form on \(k\) coordinates has Hilbert--Schmidt norm \(O(k)\), giving
\(C^k k^{3k/4}\), while one-forms cost at most \(C^k k^{k/2}\) by Hadamard. Splitting the variables
costs only an exponential. A fixed product of operators on a bounded-degree test form uses degree
\(m+O(1)\) and time bounded by a fixed constant, so simplex volume \(C^m/m!\) ensures summability, also
after a fixed number of derivatives and on the faces. At fixed initial row, bounded derivatives of the
smooth statistics used below give the stated entry bounds. In any fixed multi-product one uses
\eqref{eq:2} once on the complete composable list, with an extra factor of \(M\) per join before
merging. This proves the absolute rearrangements, including for nonsummable \(p\) in the unweighted
fibre sense. One can test each total arrow separately by convolution against inputs concentrated at a
unit arrow, with scalar coefficient one.

\section{Uniform estimates}\label{sec:5}

We give the details since these estimates let us apply the new norm in \eqref{eq:2}. Fix \(0<\nu<1/2\)
and a smooth even probability density \(\varphi\) supported on \([-1,1]\) with smooth nonnegative square
root. For \(L\) a large integer and then \(n\) sufficiently large let \(J\) be least with \(6^{J-1}\ge
L^2\), \(j_*\) greatest with \(6^{10(j_*-1)}L/n\le1/32\). Put
\[
 r_j=6^{\min(j,J)-1} L^2,\quad \delta_j=6^{10(j-1)}L/n,\quad
 P_0(v)=\delta_{z(v)},\quad P_j=\varphi_{\delta_j}*P_{j-1}.
\]
The convolution is in the memory coordinate with density rescaled to radius \(\delta_j\), using constant
extensions at the ends. For \(j<j_*\) take \(Y_j(v)\) and \(B_j\) from Section~\ref{sec:3} on \(P_j(v)\)
for \(r_j,r_{j+1},\epsilon_j=\epsilon_*/(1+j)^2\). For \(j=j_*\) write \(r=r_{j_*}\). Use for
\(Y_{j_*}\) the vector of smooth squared cutoffs of scores at radius \(r\), zero through \(0.58\), one
from \(0.69\), divided by a smooth positive upper bound of their sum equal to the sum when at least one.
Take \(B_{j_*}\) to be the ordinary dot product.

Choose fixed \(0<\rho<1/32\) so small that each last-scale score varies by less than \(0.01\) over
\(2\rho\), possible since \(\delta_{j_*}\ge1/(32\cdot6^{10})\). Define
\[
 q(z)=q_r(P_{j_*}(-1/2)),\qquad
 \pi(z)=(\varphi_\rho*Y_{j_*})(-1/2).
\]
For \(q>0.70\) this is a probability with all centres having midpoint score above \(0.57\), hence
support of size at most a constant \(N_*\) depending on \(L\), independent of \(n\). Set
\(\delta_{j_*+1}=\rho\). Start with point mass \(\sigma_{j_*+1}\) at \(-1/2\) and recursively put
\(\sigma_j=\varphi_{\delta_{j+1}}*\sigma_{j+1}\). At step \(j\), sample \(v_0\) with law
\(\sigma_{j+1}\) and conditionally independent \(u,v\) with density \(\varphi_{\delta_{j+1}}\) about
\(v_0\). Set
\[
 A_j=-\mathbb E B_j\left(\int_v^u dY_j(w)\,dw,Y_j(u)\right),\qquad
 \vartheta=\tau(n\sum_{j<j_*} A_j+n^{1+\nu}A_{j_*}),\quad 0\le\tau\le1.
\]
All the windows contributing to the connection, including the earlier convolutions, lie inside
\((-1,0)\). Take \(0<\epsilon_*<10^{-3}\). With \(z'=F_Tz\), \(2\le T\le9\), we obtain, for
\(c_0=\rho/5\) and some \(c_1>0\),
\begin{equation}\label{eq:6}
\begin{aligned}
 \log\Phi&\le\tau\bigl(C\epsilon_* n+2(V(z)+\Delta)/L\\
 &\qquad   -c_0n\,1_{\min(q(z),q(z'))\le0.72}
  -c_1 n^{1+\nu}\|\pi(z)-\pi(z')\|_2^2\bigr).\end{aligned}
\end{equation}
Indeed the time velocity of \(Y_j\) is its memory-coordinate derivative. The negative of \(A_j\) on that
velocity is the mean pairing of the difference at \(u,v\) with the value at \(u\). Apply \eqref{eq:3}
conditionally. The intermediate terms cancel because the conditional mean of \(P_j(u)\) is
\(P_{j+1}(v_0)\). The first loss \(1/5-C_{r_1}\) is at most \(1-q_{r_1}\), bounded by the variation on
the first window divided by \(L^2\). Integrating counts each jump for at most \(2L/n\) units of time. At
the last scale the deficit \(1/5-C_r\) equals \(1/5\) throughout a time interval of length \(\rho\)
adjacent to a bad endpoint. The last pairing is a sum of conditional variances. Differentiating the
averaging kernel for \(\pi\), subtract the mean and apply Cauchy--Schwarz against its square root. This
bounds \(\|\pi'(F_sz)\|_2^2\) (velocity in \(s\)) by \(4\|(\sqrt{\varphi_\rho})'\|_2^2\) times the
variance sum. A further Cauchy--Schwarz over \(T\le9\) proves \eqref{eq:6}.

\subsection{Conjugation and the three estimates}

Conjugate the kernels by \(Z(z,I)=e^{\kappa V(z)}(\zeta n)^{|I|}\), using \(Z^{-1}RZ,Z^{-1}SZ\), with
\(\kappa=\kappa_0/4\). We claim for \(\gamma=c_0/10\), after choosing small positive
\(\epsilon_*,\zeta\), then large \(L\), that their absolute row variations have scalar majorants in the
sense of \eqref{eq:2} with the following norm bounds
\begin{equation}\label{eq:7}
\begin{array}{ll}
 \le e^{\gamma n}&\text{uniformly},\\
 \le e^{-cn^2}&\text{on }m>n^2\text{ or }\Delta>n^2,\\
 \le e^{-9\gamma n}&\text{at }\tau=1\text{ if }\min(q(z),q(z'))\le 0.72\\
 &\text{or }\|\pi(z)-\pi(z')\|_2>\tfrac12 n^{-\nu/4}.
 \end{array}
\end{equation}
Here the bounds are for the absolute integrals before pushforward.

\subsection{Bounds on the curvature}

To verify this, use absolute jump coordinates \(v_i\) on the concatenated path, including both initial
and appended jumps, and put \(\ell_i=1+\) jump distance, using 1 at \(T\). In these coordinates
\(\partial_iP_j\) is the difference of the two adjacent Dirac masses times the convolved density centred
at the jump, bounded by \(C/\delta_j\) and supported in radius \(2\delta_j\). The join at zero is fixed.
The kernel representing \(A_j\) in \(w,u\) has density
\[
 K_j(w,u)=\int 1_{[v,u]}^{\mathrm{or}}(w)
    \varphi_{\delta_{j+1}}(u_0-u)\varphi_{\delta_{j+1}}(u_0-v)\,dv\,d\sigma_{j+1}(u_0).
\]
It is uniformly bounded by the marginal density bound \(\|\varphi_\rho\|_\infty\), and supported on
\(|w-u|\le 2\delta_{j+1}\). A jump derivative of \(Y_j\) has integrated \(\ell^1\)-norm bounded by
\(C_L(1+j)^C\), and its time derivative has pointwise \(\ell^1\)-norm bounded by this divided by
\(\delta_j\), by Section~\ref{sec:3}. The same fixed-order smooth bounds are uniform for varying input
lists since the time derivative of \(P_j\) is bounded in \(\ell^1\) by \(C/\delta_j\). Thus contracting
curvature with the velocity costs at most \(C_L n^{1+\nu}\) per entry, using the fixed bound on
\(\delta_{j+1}/\delta_j\). Consequently \(y_i\) costs this times \(u_i\). All fixed-order derivatives in
fixed coordinates cost only powers of \(n\) for fixed \(L,\epsilon_*\).

For \(k\) even, a product of \(k/2\) fixed-time curvature factors \(\bar\Omega_{s_i}\) on \(k\) jump
coordinates \(H\) has absolute coefficient at most
\begin{equation}\label{eq:8}
(\delta n^{3/4} k^{1/4})^k \prod_{i\in H}\ell_i,
\end{equation}
with \(\delta\) arbitrarily small by taking \(L\) sufficiently large and then \(n\) large. For the
verification represent every time translate in the same Hilbert spaces of measures \(Y_j(u)_\omega\,du\)
summed over auxiliary coordinates \(\omega\) on the concatenated path. The jump vectors are
\(\Xi_{ij}=(\partial_i Y_j)/Y_j\), zero on vanishing coordinates. By \eqref{eq:4},
\[
 \|\Xi_{ij}\|\le C_{\epsilon_*}(1+j)^{12}6^{2(j-1)}
                    \ell_i/\sqrt{\delta_j}\quad(j<j_*).
\]
Indeed \(r_j\le6^{2(j-1)}\) at the frozen scales. The last scale costs \(C_L\ell_i\) by the squared
cutoff and the finite ball bound. The translated kernel \(K_j B_j\) antisymmetrized represents \(dA_j\)
up to sign. Its Hilbert--Schmidt norm is \(O(\sqrt{\delta_{j+1}})\) by the width bound and the mass
bound. Divide the kernels by \(\omega_j=(1+j)\sqrt{\delta_{j+1}}\) for \(j<j_*\) and use
\(\omega_{j_*}=1\). The direct sum has uniformly bounded Hilbert--Schmidt norm. Multiply the vectors by
\(\sqrt{n\omega_j}\) and additionally by \(n^{\nu/2}\) at the last scale. The resulting squared norm is
bounded by
\[
 \ell_i^2\left(C_{\epsilon_*} n^{3/2} L^{-1/2}
           \sum_{j\ge1}(1+j)^{25}6^{1-j}+C_L n^{1+\nu}\right).
\]
The exterior power estimate in Section~\ref{sec:4} gives \eqref{eq:8}.

\subsection{Summation over degrees and lengths}

For a coefficient of degree \(k\le m+3\) before integration, excluding \(\Phi\) and the algebra
coefficients, the bound is
\begin{equation}\label{eq:9}
C^{m+1} e^{o(n)}(\zeta n)^k(1+k/n)^{k/4}\prod_{i\in H}\ell_i.
\end{equation}
For fixed-time curvature terms use \eqref{eq:8} with \(\delta\le\zeta\). For \(d\) factors \(dt_i\wedge
b_{t_i}\) the time differentials are prescribed and distinct. Hadamard costs \((C_L n^{1+\nu}\sqrt
d)^d\), absorbed by \((\zeta n)^{2d}(1+2d/n)^{d/2}\) since \(\nu<1/2\). For \(d\) factors of \(y_i\) the
same cost has an extra factor \((9/d)^d\) from distinct interval lengths. After division by \((\zeta
n)^d\) the supremum is \(\exp(O_{L,\zeta}(n^{2\nu}))\). Splitting coordinates costs an exponential with
absolute base. Cutoff derivatives and the one initial derivative in \(D_0R\) cost polynomial factors by
the preceding derivative bounds and the formula for \(d\log\Phi\). They can also replace a bounded
number of factors by differentiated ones, keeping the same estimate with a polynomial loss. All
parameter-dependent fixed powers are absorbed in \(e^{o(n)}\).

For row degree \(|I|\) and column degree \(|I'|\) we need \(k=m+|I|-|I'|\). The column pullback replaces
at most one differential by \(dT\), so costs at most \((m+1)2^m\) summing over monomials. Conjugation
leaves \((\zeta n)^m\), and the jump product in \eqref{eq:9} is at most \(C_\kappa^k
e^{\kappa(V(z)+\Delta)/2}\). Since \(V(h^{-1}F_Tz)\le\Delta\), taking \(2/L\le\kappa/2\) leaves an
exponential cost at most \(e^{2\kappa\Delta}\) from \eqref{eq:6}, \eqref{eq:9} and the variation
conjugation together. This allows inserting a further \(e^{\kappa_0\Delta/2}\) in the majorant. With
simplex volume \(9^m/m!\), \eqref{eq:2} now bounds the norm of the scalar majorant at length \(m\ge1\)
by
\[
 e^{o(n)+C\epsilon_* n}
 \left(C_{\kappa_0,M}\zeta\,\frac nm(1+m/n)^{1/4}\right)^m.
\]
Up to \(m=n\) the sum of the powers is bounded by \(e^{C'_{\kappa_0,M}\zeta n}\) by the exponential
series. From \(n\) on the base is at most \(2 C_{\kappa_0,M}\zeta(n/m)^{3/4}\). Make this less than
\(1/2\) and \(C\epsilon_*+C'_{\kappa_0,M}\zeta<\gamma/2\). The spare weight handles the \(\Delta\) tail.
In the final restriction in \eqref{eq:7} the penalty in \eqref{eq:6} is at least \(c_0n\) for large
\(n\). This proves \eqref{eq:7}.

\section{Sampling on bisections}\label{sec:6}

First the identities \eqref{eq:5} are identities of measure kernels, including separately the
coefficient at each arrow. Indeed for each fixed output row and arrow, absolute total variation and the
corresponding bounds for products follow from \eqref{eq:2}, \eqref{eq:7}, and convolution of majorants.
For unweighted rows remove the conjugation at the endpoints, which costs at most the fixed initial \(Z\)
since the terminal \(Z\) is at least one. At intermediate rows it cancels. On each fibre the countably
many lists and smooth integrals give measurable kernels. Equality on test forms determines them. To
check this use
\[
       f_{\xi,\psi}(z)=\int_{-1}^0\psi(u)\,1_{\{z(u)=\xi\}}\,du
\]
for labels \(\xi\) and a countable system of smooth positive bumps on rational interior intervals. These
separate reduced memories. Products times a fixed wedge of their differentials are allowable test forms.
Applying a continuous linear functional to the coefficient measure, equality on these products gives
equality against that wedge by uniqueness of finite measures on the countable separating coordinates,
for example by polynomial approximation on a product of compact intervals and the Borel isomorphism onto
the image. There are countably many monomials and labels in a fixed fibre. On a neighbourhood in a fixed
open simplex each jump can be isolated by one such interval so that the differential is a nonvanishing
multiple of the corresponding coordinate differential. This recovers every monomial separately. Thus
\eqref{eq:5} holds and survives conjugation.

\subsection{Discretizing the memory}

Retain reduced memory lists of at most \(n^2\) jumps. On the space of lists with a given number of jumps
and a fixed basis monomial the projection to \(X^+\) is étale. The restriction \(V\le n^2\) is compact
since the arrow entries are in a compact ball, and equality of two labels is clopen in a fibre product
of étale charts. Cover these lists by finitely many relatively compact sections in \(V<n^2+1\). Choose
nonnegative continuous weights \(w_i\) of compact support inside the sections with sum one on \(V\le
n^2\) and at most one everywhere. Reserve the clopen constant-unit lists as one separate section of
weight one. Use identical charts and weights for all monomials on the same lists. Here and below the
weights are on lists, so different representing charts of a single list contribute together in this sum.

For each list length partition the open simplex of times into finitely many small Borel pieces with a
representative in each. Include constant paths separately. For each chart and piece form a sampled row,
evaluating at the representative on the local section and multiplying by a continuous cutoff \(l_i\)
equal to one on the support of \(w_i\), between zero and one, supported compactly inside that section.
For a column integrate over the piece on its list and multiply by \(w_i\). Extend by zero outside the
charts. Thus for a row chart \(i\), column chart \(j\), and arrow \(g\), the row uses its section at
\(r(g)\) and the column its section at \(s(g)\). This defines matrices over \(B\), with the coefficient
indices of \(p\) inside these blocks. To justify membership first retain boundedly many increments and
cut each increment continuously to compact support, using the scalar unit component unchanged. Products
of finitely many such supports have finitely many local branches near any output arrow, by compactness
and étaleness. In each branch equality of labels and the reduced terminal list are locally determined
for each fixed choice of times. The time partitions have no base dependence, so integration of the
scalar weights is continuous by dominated convergence, including at chart boundaries by the cutoffs. The
algebra coefficients are continuous sections, even for upper semicontinuous norm fields. The discarded
tails tend to zero in our norm by \eqref{eq:2}, \eqref{eq:7}, using the stronger exponential bound in
the proof for unbounded increments. The same argument proves norm continuity in \(\tau\).

The sampling operation does not increase scalar row majorants. Each matrix product inserts the sum of
\(w_i l_i\) on the intermediate list and replaces intermediate times by the representative. The first
loss occurs only on columns with \(V>n^2\) or more than \(n^2\) jumps. Such a column requires
\(\Delta>n^2\) or \(m>n^2\), so by \eqref{eq:7} this loss is \(O(e^{-c'n^2})\) in products of bounded
length. The replacement error can be made as small as desired in scalar majorant norm for fixed \(n\).
Indeed for a fixed initial list, varying its times preserves each terminal memory, output arrow and
terminal differentials in the integral since \(T\ge2\). All scalar factors in the initial variables
extend continuously to the closed time simplex, keeping the prescribed list in \(V\) even on a face. On
compact increment supports and bounded lengths this continuity is uniform over the compact initial list
supports, the integration domains and \(\tau\), using Section~\ref{sec:3}. Thus the oscillations in row
variation there have arbitrarily small multiples of finite scalar convolutions as majorants. Tails are
uniformly small by \eqref{eq:7}. Use \eqref{eq:2} on either side of each such error. In particular take
the total error at most \(e^{-c'n^2}\), decreasing \(c'>0\) if necessary. We can at once require
oscillations of \(q,\pi\) on each time piece at fixed list to be below \(0.005,\tfrac14 n^{-\nu/4}\)
respectively, using the \(\ell^2\)-norm on the latter.

Call the resulting sampled matrices \(R_\tau,S_\tau\). They have norm at most \(e^{\gamma n}\) and
satisfy \eqref{eq:5} up to \(O(e^{-c'n^2})\). At zero connection put \(J_n\) equal in degree zero to the
column \(l_i e^{-\kappa V}\) times the identity coefficient matrix, zero in other degrees, and \(C_o\)
the reserved base-row projection onto the original block. These are scalar matrices on units. Then
\(C_oJ_n=1\), and with \(B_n=C_oR_0\) we have
\[
       R_0=J_nB_n,\quad S_0=0,\quad pB_n=B_n,\quad
                          \|B_nJ_n-p\|\le e^{-c'n^2}.
\]
The first three equalities use Section~\ref{sec:4} since restricting and weighting the terminal columns
commutes with left convolution on the output. The last bound uses \eqref{eq:7} and the partition sum,
since \(J_n\) is independent of times. Replace \(B_n\) by \(B_n+(p-B_nJ_n)C_o\). This makes the last
equality exact, preserves \(pB_n=B_n\), and costs at most \(e^{-c'n^2}\). The resulting \(J_nB_n\) is an
even projection in the algebraic sense supported on the even summand, equivalent to \(p\) by the
rectangular factors.

\subsection{The endpoint at full connection}

At the other end assign each sampled index its probability \(z_i(x)\) on the range fibre, defined on the
chart where \(q>0.70\) by the sampled \(\pi\). Multiply entries at \(g\) by continuous masks between
zero and one on both \(q\)'s, vanishing through \(0.705\) and one from \(0.71\), and on
\(\|\pi_i(rg)-g\pi_j(sg)\|_2\), one through \(\tfrac34 n^{-\nu/4}\) and zero from \(n^{-\nu/4}\). This
changes the two matrices in norm by at most \(e^{-9\gamma n}\) each, since all changed terms for the
true terminal path lie in the last restriction in \eqref{eq:7}. For the threshold \(3/4\) use the strict
oscillation bound. Where a retained entry is nonzero both labels are defined, and their
\(\ell^1\)-distance after transport is at most \(\sqrt{2N_*}n^{-\nu/4}\).

For continuity of later diagonal operations one can extend the labels globally. Use a cutoff in \(q\)
and on the chart equal to one on the possible support of retained rows and columns and supported where
\(q>0.70\) in the chart. Interpolate there with the point mass at \(1_x\), using that point mass
elsewhere. This is continuous with support locally on finitely many sections, and support size bounded
by \(N=N_*+1\). The retained entries are unchanged. Put the same labels on copies and coefficient
indices. Say that a matrix has propagation at most \(a\) if at every nonzero coefficient at \(g\) the
two labels obey
\[
                \|z_i(rg)-g z_j(sg)\|_1\le a .
\]
Require the condition for both scalar and ideal channels. It adds under multiplication by the transport
isometry and remains valid for sums at the larger of the two bounds.

\subsection{An almost idempotent}

Attach the two small changes to the path by line segments. Setting \(\eta=2\gamma\) gives bounds
\(e^{\eta n}\) for the norms and \(e^{-3\eta n}\) for the errors in \eqref{eq:5} for all large \(n\),
since the relations have degree at most three. As in \cite[Section 3]{Q} form the even/odd block matrix
\[
                   V=\begin{pmatrix}R^2&(1+R)S\\ S&1-R^2\end{pmatrix}.
\]
Use the corresponding parity blocks. Its defect is at most \(C(1+\|R\|+\|S\|)^2\) times the two relation
errors by block multiplication, hence \(O(e^{-\eta n})\). Its initial value is the corrected even
idempotent plus an odd identity and its final propagation is \(O(n^{-\nu/4})\). Apply the binomial
correction truncated after \(\lceil\log n\rceil\) terms. The error from the exact correction is
\(e^{-\omega(n)}\), meaning smaller than every fixed exponential in \(-n\). The final matrix \(v_n\)
consequently satisfies
\begin{equation}\label{eq:10}
\begin{gathered}
 \|v_n\|\le e^{O(n)},\quad \|v_n^2-v_n\|\le e^{-\omega(n)},\quad\\
 \operatorname{prop}(v_n)=o(1),\qquad
 [\mathcal P(v_n)]=[p]+[1_{\mathrm{odd}}].\end{gathered}
\end{equation}
All norm estimates also hold after taking scalar parts. The labels vary continuously over \(X^+\), which
is why the next step uses tuple subgroupoids.

\section{Bott multiplication with moving tuples}\label{sec:7}

Let \(d_j(z)=j(z_{(j)}-z_{(j+1)})\), \(1\le j\le N\), with masses in nonincreasing order padded by
zeros. These functions are continuous, transport invariant, \(2j\)-Lipschitz in \(\ell^1\), and sum to
one. Where \(d_j>0\) the set \(U_j(z)\) of the top \(j\) labels is defined and varies as a local section
of the space of unordered distinct \(j\)-tuples of arrows with common range. If \(d_j(z)>2j\|z-z'\|_1\),
the set is identical for \(z'\).

Use \(\Sigma=(S^2)^N\), each sphere the compactification of a plane with coordinates \((\theta_j,u_j)\).
Write \(a=1/(20N)\), let \(\Sigma_0\) be the union of the coordinate infinities and the region where all
\(u_j\le6a\). At finite points write \(I=\{j:u_j\ge6a\}\). Starting with \eqref{eq:10} perform
\cite[Proposition 2.3]{Q} with the following continuous diagonal functions, for \(0\le s\le1\). At stage
\(j\) take a loop \(\Theta(\theta_j)\) of winding one based at one outside a compact set. At row \(i\)
and unit \(x\), put \(b=u_j-sd_j(z_i(x))\). Let \(D_0\) be one for \(b\le-a\) and zero for \(b\ge a\),
and \(H\) one for \(|b|\le2a\) and zero for \(|b|\ge3a\), interpolated continuously between zero and
one. Starting with \(v=v_n\), each stage replaces \(v\) by
\[
\begin{gathered}
 U=1+D_0v(\Theta-1),\quad W=1+D_0v(\Theta^{-1}-1),\\
 E=\binom{U(2-WU)}{1-WU}\begin{pmatrix}W&1-WU\end{pmatrix},\\
 \qquad v'=e+H(E-e)H,\quad e=\operatorname{diag}(1,0).
\end{gathered}
\]
The row times column is one, so \(E\) is idempotent. The new matrix extends by \(e\) at that infinity.
Each stage at most quintuples propagation, and the norm grows by a fixed polynomial. Along any
contributing path of at most five matrix entries, every argument \(b\) differs from the initial one by
less than \(a\) for large \(n\), by propagation and the Lipschitz estimate. Consequently in rows or
columns where \(H\ne1\) we may calculate \(E\) using a constant \(D_0=0\) or \(1\) according to the
sign. For zero we obtain \(e\). For one both \(UW-1\) and \(WU-1\) are
\((v^2-v)(\Theta-1)(\Theta^{-1}-1)\), so every block of \(E-e\) has a defect factor. Diagonal cutoffs
are contractions in the norm of Section~\ref{sec:2}. Splitting \(E-e-H(E-e)H\) into a left and a right
cutoff therefore bounds \(\|E-v'\|+\|(v')^2-v'\|\) by a fixed polynomial of \(1+\|v\|\) times the old
defect. The estimates persist over all \(N\) stages.

Correct the last matrix exactly by the binomial series. Its class at \(s=1\), projected to the summand
reduced in all sphere variables, equals the exterior Bott product of \([\mathcal P(v_n)]\), up to a
fixed orientation. Indeed use the homotopy to \(s=0\). There one can deform \(v_n\) by the tiny segment
to its exact correction, needing no propagation bound since the cutoffs are constant in the indices.
With an idempotent input the truncated matrix is the exact Milnor idempotent. The column displayed above
gives its frame on the transition hemisphere, glued to the constant frame by \(1+v(\Theta-1)\) on the
other side. Thus each reduced component is the exterior Bott product. This uses Banach algebra Bott
periodicity.

\subsection{Matching tuples}

Call the final corrected idempotent at \(s=1\) \(p_\Sigma\), and use \(p_\Sigma^{\mathrm{sc}}\) for the
image of its scalar part under the splitting into \(B\). We show their \(K\)-classes are equal. At a row
\(i,x\) where any of the \(H\)'s vanishes, at that stage the row and column become isolated scalar
blocks, with entries only between copies of the same index at the unit. Further stages preserve this
property. In particular the whole matrix is scalar on \(\Sigma_0\), by the sum of the gaps. At a finite
point outside \(\Sigma_0\), any non-isolated entry requires \(d_j(z_i(x))>3a\) for every \(j\in I\), and
similarly at the column. Small propagation forces the tuples \((U_j)_{j\in I}\) to agree after
translation by the arrow. These rules are closed under matrix products, and hence persist after
correction. Here \emph{scalar} includes continuous functions on units. Conditions on the ideal part
involve only the original groupoid \(G\).

\subsection{Proper subgroupoids}

We give details of the \(K\)-theory argument for these rules. For nonempty \(I\), take the disjoint
union of copies of \(X\) indexed by the final rows, restricting each copy to the open set where all the
specified gaps are positive. The arrows \((i,g,k)\) from \((k,sg)\) to \((i,rg)\) that transport all
specified tuples exactly form an open subgroupoid \(H_I\) of the matrix amplification of \(G\), since
equality in each finite tuple chart is open. It is proper. On compact subsets of the unit space all
tuple values range over compact sets of arrows, and a transporting \(g\) must be \(u v^{-1}\) for
corresponding tuple entries. The matching condition is closed there by Hausdorffness of unordered
tuples. Each source and range fibre has cardinality at most the number of rows times \(N\). In fact all
allowed arrows project to a fixed compact set of \(G^+\) by the finite compact supports of the label
charts and the unit section. For \(G\) with noncompact units, the only possible noncompact part is
diagonal unit arrows in \(G\).

Let \(J_I\) be the closed subalgebra of matrices with entries in \(D(G,N)\) vanishing off \(H_I\). Its
\(K\)-theory is zero. To see this first cut the unit space of \(H_I\) to relatively compact open subsets
\(V\) by restricting both ends. On each \(H_I|_V\) the closure of its compactly supported sections in
the matrix algebra is isomorphic as a Banach algebra to the reduced crossed product of that groupoid
with the pulled back coefficients. Indeed the projected arrow supports range in a compact set of \(G\)
by properness, so the norm equivalence of Section~\ref{sec:1} and the bounded fibre counts apply. To
prove that the crossed product has zero \(K\)-theory, cover \(H_I|_V\) by its individual row reductions.
Each is a proper open subgroupoid of \(G\), where \(N\) is zero by assumption. The saturated open sets
of these reductions cover the unit space. On each saturation restriction gives an equivalence of
groupoids to its single-row reduction, with the indicated coefficients. The same holds after restricting
to intersections of saturations by open invariant subsets. Thus the reduced crossed products on the
intersections have zero \(K\)-theory by \(KK\) descent and groupoid equivalence. Their ideals cover the
reduced crossed product, so repeated Mayer--Vietoris proves vanishing of its \(K\)-theory. This last
argument only needs vanishing on the single-row reductions. It avoids needing an assertion of \(KK\)
descent across arbitrary covers.

The union of those section algebras is dense in \(J_I\). Indeed first cut entries to a compact set of
arrows by scalar cutoffs converging strongly. On that compact set a section vanishing off an open arrow
set is uniformly approximable by sections supported compactly inside the open set, by upper
semicontinuity and cutting away the region of small norm. Use Section~\ref{sec:1} and take \(V\)
containing all endpoints. Thus \(K_*(J_I)=0\).

\subsection{Excision over the cells}

Consider now the closed algebra of continuous matrix functions on \(\Sigma\) with scalar values on
\(\Sigma_0\), with ideal part in \(J_I\) elsewhere, and with scalar part respecting the same matching
where all gaps are defined, permitting also the identity arrow between copies of a single original
index. More explicitly allow a scalar entry at a unit between two indices if their specified tuples
exist and agree, or if the indices are copies with the identical label function from the same original
index. This extra permission at undefined tuples adds only blocks among copies of the same invalid
index. The rules define a subalgebra, and the scalar splitting preserves it. Both displayed idempotents
belong to it.

The kernel of the scalar projection consists of continuous fields vanishing on \(\Sigma_0\) and lying in
\(J_I\) elsewhere. Subdivide the spheres along \(u_j=6a\) and the point at infinity, so \(\Sigma_0\) is
a subcomplex and \(I\) is fixed on each other open cell. At a face the permitted ideal space only
decreases. Thus restriction from one skeleton to the preceding is onto by extending within the Banach
space \(J_I\) over each cell (or by radial interpolation to zero at its centre). The successive kernels
are finite sums of suspensions of the \(J_I\), with zero contribution on \(\Sigma_0\). Excision proves
that the entire kernel has zero \(K\)-theory. It follows that \([p_\Sigma]=[p_\Sigma^{\mathrm{sc}}]\)
also in the unconstrained algebra. Taking the fully reduced component, Bott periodicity and
\eqref{eq:10} give \([p]=[p_0]\). This proves \eqref{eq:1} and completes the proof of
Theorem~\ref{th:et}.\hfill\qedsymbol

\section{Ordinary Baum--Connes at zero lower decay rate}\label{sec:8}

For a finitely generated group take the unconditional norm \(f\mapsto\|\lambda(|f|)\|\),
submultiplicative by pointwise domination of the convolution. Denote the completion by \(D_u\). For a
matrix \(T\) of finite-support functions, use the maximum row sum of the entry \(D_u\)-norms here. If
\(T\) has size \(d\) and propagation \(l\ge1\), then
\[
\begin{gathered}
 \|T^m\|_{M_d(D_u)}\le d\,C_{ml}\,\|T\|_{M_d(C^*_r)}^m,\\
 C_R=\sup_{\operatorname{supp}f\subset B_R,\,\|f\|_2=1}\|\lambda(f)\|.
\end{gathered}
\]
Indeed every entry has \(\ell^2\)-norm at most the operator norm by applying to the identity basis
vector. Along the radii of the hypothesis choose \(m=\lfloor R/l\rfloor\). Applying this inequality to
powers of \(T\) or directly using the spectral radius formula and the reverse continuous inclusion
yields equality of spectral radii. Thus any finite-support matrix with defect of norm \(<1/4\) in the
reduced algebra can be corrected by the binomial series already in \(D_u\), since the spectral radius of
four times the defect is less than one. The same holds for continuous families in a common finite
support by the uniform estimate. This gives surjectivity on \(K_0\) by approximation and injectivity by
approximating a stabilized idempotent homotopy with prescribed finite-support approximate endpoints. At
the endpoints first approximate in \(D_u\) so the corrected endpoints stay in the initial classes. For
\(K_1\) use the same argument on loops with scalar base point to compare \(K_0\) of suspensions,
preserving the base point in the finite approximations. By compatibility of assembly and
Section~\ref{sec:1} the reduced map is an isomorphism.

For countable groups take the directed union of finitely generated subgroups. The reduced inclusions are
isometric and have dense union. Topological \(K\)-theory and assembly commute with the union,
equivalently use induction from finite-radius proper Rips stages whose finite displacement sets generate
a finitely generated subgroup. For a group with RD the restriction of the given length to each such
subgroup is bounded above by a constant times word length, and the reduced norms of subgroup elements
are unchanged. Thus each \(C_R\) there grows at most polynomially. This proves
Theorem~\ref{th:rd}.\hfill\qedsymbol

\section{Locally compact groups without discreteness}\label{sec:9}

We now prove Theorem~\ref{th:gp}. Evaluation at an individual group element may be unbounded. We use
clopen tests on increments and dual tests on the completed outputs.

\subsection{Reduction and almost connected groups}

We use Meyer and Nest \cite[Theorems 4.7, 5.2 and 8.5]{MN} and Lafforgue \cite[Sections 1.6--1.7 and
Theorem 3.2.1]{L}. As in \cite[Section 8]{Q}, take a Dirac triangle. Its complementary term \(N\)
restricts to zero in \(KK\) at every compact subgroup. The functor \(K_*(D(G,-))\) acts on \(KK^G\) by
\cite[Proposition 1.6.10]{L} and is homological and preserves countable coproducts by the splitting and
cone arguments of Section~\ref{sec:1} (the compact \emph{upper} norm bound needs no discreteness). The
comparison from a common completion to it and to the reduced crossed product is natural on \(KK\) by
\cite[Sections 1.6--1.7]{L} or Lemma 1.6.11 there. For compactly induced coefficients these comparisons
are isomorphisms by properness and \cite[Lemma 1.7.8]{L}. Therefore both are isomorphisms on the
localizing category generated by these coefficients. The compatibility with assembly follows from
\cite[Propositions 1.7.4--1.7.6]{L}. This reduces the assertion to \eqref{eq:1} with this new notion of
\(N\).

For every almost connected closed subgroup \(H\), restriction of \(N\) still has this vanishing property
on compact subgroups. We claim \(K_*(D_H(H,N))=0\) for \emph{any} unconditional completion \(D_H\) for
\(H\). Here is the argument of \cite[Proposition 8.7]{Q} with its completion dependence made explicit.
Modulo its amenable radical the almost connected group maps onto a semisimple Lie group \(Q\) with
finite component group and centre-free identity component. This follows by first factoring by a compact
normal subgroup with Lie quotient by Gleason--Yamabe, then removing the solvable radical and the centre
of the connected semisimple part, all characteristic there and amenable, and factoring the remaining
amenable radical. Equivalently use Kasparov's lemma in \cite[Section 5.6]{K}. If \(K\subset Q\) is
maximal compact its inverse image \(\widetilde K\subset H\) is amenable, so restriction of \(N\) to
\(\widetilde K\) vanishes in \(KK\) by \cite[Theorem 8.5]{MN}. For compact \(Q\) this suffices.
Otherwise \(Z=Q/K=Q^\circ/(K\cap Q^\circ)\) is a simply connected nonpositively curved symmetric space
with bounded parallel curvature and proper isometric \(Q\)-action. The Dirac and dual Dirac product
\(\gamma_Z\) factors through the Clifford algebra of \(TZ\). Pulled back to \(H\) and tensored with
\(N\), this intermediate algebra is induced from the Clifford fibre tensored with
\(\operatorname{Res}_{\widetilde K}N\), hence zero, by the induction tensor identity \cite[Section
3.2]{MN}. Thus the product with \(1_N\) is zero in \(KK^H\).

By \cite[Theorem 3.2.1]{L} \(\gamma_Z\) maps to one in Banach \(KK\) for every length \(g\mapsto
d(o,go)/i,\ i=1,2,\ldots\). Pull back the homotopies along \(H\to Q\), which keeps the exponential
estimates on both modules, and take the exterior product with \(N\). The product comparison \cite[Lemma
1.6.3 and the discussion following Theorem 1.7.12]{L} applies since the coefficient at both ends of the
homotopy is the scalar algebra and its projective tensor product with \(N\) is \(N\). It follows that
\(1_N\) becomes zero in Banach \(KK\) for the pulled-back lengths. They vanish uniformly on compact sets
as \(i\to\infty\). Proposition 1.7.1 of \cite{L} therefore says the descent action of \(1_N\) on
\(K_*(D_H(H,N))\) is zero, for each unconditional \(D_H\). This is the identity action, proving the
claim.

\subsection{Coset memory and positive bounds}

We may work inside compactly generated open subgroups. Indeed a compactly supported approximate
representative of a \(K\)-class lies there, and the restricted completion is isometric by extension by
zero. The corrected idempotent stays in that algebra. Such a subgroup still has \(N\) vanishing on
compact subgroups. We may therefore take \(G\) compactly generated. Take a compact open subgroup in the
totally disconnected \(G/G^\circ\) by van Dantzig and write \(U\) for its inverse image. The transitive
discrete \(G\)-space \(Y=G/U\) admits a connected \(G\)-invariant graph of bounded degree. For example
join translates of the base point \(o=U\) to translates of its images under a compact symmetric
generating set. There are finitely many double cosets and \(U\) has finite orbits since the action
factors through the quotient where its image is compact. Take \(\ell(g)=d(o,go)\). Stabilizers of
nonempty finite tuples of finite nonempty subsets are open almost connected subgroups. In the quotient
these stabilizers are closed and contained in a finite union of compact cosets. Their inverse images
contain \(G^\circ\).

Use \(Y\) instead of a range fibre with the same base \(o\) at every occurrence. It has the ball count
of Section~\ref{sec:2} and isometries of Section~\ref{sec:3}. Use the ordinary unitization of \(D(G,N)\)
and the norm of Section~\ref{sec:2} with the scalar channel an extra atom \(*\) acting identically. For
a product of increments, scalar atoms are omitted in the group product, and all-atom products give the
scalar channel. The prefixes in the memory are \(b_i o\). All dependence on increments in the path
formulas is via the discrete values of finitely many translated labels. In particular the transport
\(h^{-1}\) in a terminal memory acts on the labels in \(Y\). The displacement sum \(\Delta\) is locally
constant.

For compact continuous inputs, replace the convolution sum by left Haar convolution. For any clopen
restrictions on the lists the pushed-forward coefficient densities are continuous compactly supported
functions, by solving for the last non-atom increment using left invariance. The norm bound \eqref{eq:2}
holds, by the pointwise integral triangle inequality at each product value \emph{before} applying the
unconditional norm. The all-atom term is separate. More generally, an integral scalar multiplier in the
variables of time and discrete labels can be used whenever its time integral of absolute values at each
list is bounded by \(C_m e^{\kappa_0\Delta}\). It suffices that on a compact set of increment lists,
integration gives a continuous function of those lists. This holds in all uses here, including arbitrary
Borel restrictions on terminal memories, since the list data then have finitely many clopen cases. For
matrix rows with many possible terminal cells use the bound on the \emph{sum} of the absolute integrals
over those cells at the fixed list. Taking a supremum over the initial row after this bound gives
exactly the norm control of Section~\ref{sec:2} without a dimension factor.

These multilinear operators extend by density in the weighted norm, with bound \(C_m\) times the product
of weighted norms. In particular all estimates \eqref{eq:6}--\eqref{eq:7}, including the matrix-norm
interpretation of \eqref{eq:7} after any finite column partition, persist. To make precise why the
identities survive completion, use test inputs and the following three observations.

\begin{enumerate}
\item Every expression of fixed length or a fixed finite product can be evaluated as one integral over
its full list with the joins marked, including all intermediate times. The same estimates hold for such
products by using the bound for each segment, cancelling successive \(Z\) factors. For the unweighted
test-form identities use instead the absolute estimates of Section~\ref{sec:4} at the fixed initial row.
In particular a truncation in the number of increments has arbitrarily small error. Replacing some slots
with compactly supported approximations gives convergence in the completed output norm by the
multilinear bound. The deletion identity at a zero face and the join identity are identities of
multilinear operators before imposing the idempotent condition, with the two slots on one side replaced
by their convolution on the other. They hold by Haar integration on compact continuous inputs, then by
continuity since weighted convolution is bounded. Thus one may put the exact idempotent \(p\) into all
the slots and use \(p*p=p\), without ever requiring compactly supported idempotents. This proves
\eqref{eq:5} tested on the scalar forms of Section~\ref{sec:6} with values in the completed algebra.
\item For any single row, applying any continuous linear functional of the completed coefficient algebra
to its output gives a genuine finite measure in the terminal variables. Indeed on compact inputs at
bounded length this holds directly by finite label partitions and the time integrals. The total
variation of a \emph{difference} after applying a functional of norm one is bounded by the same
multilinear difference estimate. To see this, test with arbitrary scalar simple functions bounded by one
on the terminal space. Their multipliers have the same absolute bound at each list, so \eqref{eq:2} is
unchanged. The resulting approximations are Cauchy in scalar total variation, for single kernels and the
full-list products in observation 1. Consequently equality on test forms gives equality on terminal
Borel restrictions by the determining argument of Section~\ref{sec:6} and Hahn--Banach. Conjugation also
preserves this equality by restricting first to bounded variation and form degree, where the endpoint
multiplier is bounded, and then using the weighted tail bounds. This does not require a bound on the sum
of norms in \(D\) over different memory labels.
\item For the sampling in Section~\ref{sec:6} only finitely many lists now occur by bounded geometry.
There are no moving sections or chart cutoffs. Products of sampled matrices and corresponding samples of
full-list products differ by the same errors as in Section~\ref{sec:6}. This follows first on compact
inputs, bounding the absolute integral of the difference for each complete list of increments as in
\eqref{eq:2}. In replacing an intermediate memory time by its representative, first bound the length and
displacement in each segment by \eqref{eq:7}, then only finitely many discrete cases occur, so a uniform
oscillation estimate applies. Pass to general inputs by observation 1. At connection zero the
constant-column factorization is justified by observations 1--2. At the final connection the masks are
clopen on the group because they only compare two fixed finite probabilities under a discrete action.
The same estimates give \eqref{eq:10}.
\end{enumerate}

\subsection{Completion of the argument}

Perform the Bott argument with the finitely many labels in \(Y\). Every tuple-matching set is clopen.
Thus \emph{supported on} means membership in the image of the contractive restriction by that clopen set
on the completion. The propagation and matching calculations of Section~\ref{sec:7} remain valid by
compact approximation preserving those restrictions. On a fixed open cell the allowed ideal entries are
a finite union of matrix blocks indexed by orbits of matched tuples, omitting invalid labels. One such
block is the completion of the convolution algebra with coefficients \(N\) of the transitive groupoid
with objects the finite list of indices in that orbit and arrows \(g\) taking the column tuple to the
row tuple. Use the unconditional norm \(\|\max_i\sum_k |f_{ik}|\|_D\) on scalar kernels extended by zero
to all of \(G\). This is submultiplicative on the groupoid by the same calculation as
Section~\ref{sec:2}. Haar measures are restrictions of left Haar measure to the clopen transporter sets.
A single index is a full clopen reduction. By \cite[Proposition 5.5 and Corollary 5.7]{P} this block has
the \(K\)-theory of the completion with the restricted norm on its stabilizer and the restricted
coefficient action. This avoids assuming that translations by individual elements act boundedly on
\(D\). Its \(K\)-theory vanishes by the almost connected case. Thus every cell ideal has zero
\(K\)-theory and Section~\ref{sec:7} proves \eqref{eq:1} for locally compact groups as well. This
finishes the proof of Theorem~\ref{th:gp}.\hfill\qedsymbol

\end{document}